\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Extremes and Moments in Greedy Coupon Collection},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Pbb}{\mathbb P}
\newcommand{\Ebb}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Rbb}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Extremes and Moments in Greedy Coupon Collection}
\author{Christopher D. Long}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A collector is offered a uniformly sampled batch of coupon types and keeps a
least-collected type. In a single collection, the late arrivals at any
fixed list of copy levels converge jointly to independent Poisson point
processes. The last times at those levels converge to independent shifted
Gumbels. We obtain the joint moments of fixed upper order statistics and
late counts, including the linear term in the mean completion time and
its leading variance. After a fixed fluid time we couple all remaining
arrivals of each type to successive points of one Poisson clock. A common
error has every fixed $L^p$ norm bounded by a constant times the unfinished
fraction. An exact two-time calculation shows that a single internal clock
rarely contributes extremes at two levels.
The same argument covers sampling with or without replacement, bounded random
batch sizes, and an additional independent holding probability that may tend
to one.
\end{abstract}

\section{Model and results}
There are $n$ types, initially with zero copies. Fix an integer $m\ge1$.
At each trial draw an independent batch size $J$ with a fixed law $\nu$ on
$\{0,\ldots,d\}$, where $d<\infty$ and
\[
 \mu=\Ebb J>0,\qquad p_+=\Pbb(J>0)>0.
\]
Conditional on $J$ and the past, the offers are a uniform $J$-subset
(without replacement) or $J$ independent uniform types (with replacement). The convention is fixed
throughout the process. A nonempty batch contributes one copy of a
least-collected offered type; an empty batch contributes none. Repeated
offers of one type still contribute at most one copy. Any tie rule using only
present and past information is allowed. All parameters above are fixed as
$n\to\infty$; in the subset model take $n\ge d$.

Let $C_{i,n}$ be the trial when type $i$ first has $m$ copies, and write
\[
 D_{1,n}>D_{2,n}>\cdots>D_{n,n}
\]
for these completion times in decreasing order. In particular, $D_{1,n}$ is
the time to collect $m$ complete sets. Put
\begin{equation}\label{eq:constants}
\begin{gathered}
 c=m-1,\qquad B_n=\log n+c\log\log n,\qquad
 f(x)=\frac{1-\Ebb(1-x)^J}{\mu},\\
 a_\nu=\exp\left\{\int_0^1\left(\frac1{f(x)}-\frac1x\right)\dd x\right\},
 \qquad \lambda=\frac{a_\nu}{c!}.
\end{gathered}
\end{equation}
The integral is finite: $f(x)=x+O(x^2)$ near zero and $f(x)>0$ on $(0,1]$.
All logarithms are natural. Let $E_1,E_2,\ldots$ be independent exponential
variables of rate one and $S_j=E_1+\cdots+E_j$.

\begin{theorem}[Completion extremes and moments]\label{thm:main}
For either sampling convention, the point measure
\begin{equation}\label{eq:ppp}
 \Xi_n=\sum_{i=1}^n\delta_{\mu C_{i,n}/n-B_n}
 \ \Longrightarrow\ \Xi,
 \qquad \text{$\Xi$ Poisson with intensity $\lambda e^{-y}\dd y$,}
\end{equation}
in the vague topology on locally finite point measures on $\Rbb$.
For each fixed $r\ge1$,
\begin{equation}\label{eq:order}
 (\mu D_{j,n}/n-B_n)_{j=1}^r
 \ \Longrightarrow\ (\log\lambda-\log S_j)_{j=1}^r.
\end{equation}
Every fixed absolute moment of the norm of this vector converges, as does
every mixed polynomial moment of its coordinates. Consequently,
\begin{align}
 \Pbb(\mu D_{1,n}/n-B_n\le y)&\longrightarrow
       \exp\{-\lambda e^{-y}\},\label{eq:gumbel}\\
 \Ebb D_{j,n}&=\frac n\mu\bigl(B_n+\log\lambda-\psi(j)+o(1)\bigr),
       \label{eq:mean}\\
 \Cov(D_{j,n},D_{k,n})&=\left(\frac n\mu\right)^2
       \bigl(\psi_1(\max\{j,k\})+o(1)\bigr),\label{eq:cov}
\end{align}
where $\psi$ and $\psi_1$ are the digamma and trigamma functions.
In particular the mean correction for $D_{1,n}$ is
$\log(a_\nu/c!)+\gamma$ and its variance is
$(n/\mu)^2(\pi^2/6+o(1))$.
The consecutive limiting gaps $\log(S_{j+1}/S_j)$, $1\le j<r$, are independent
exponentials of rates $j$; their mixed polynomial moments also arise as limits.
\end{theorem}

Run the same collection through a fixed level $M$. Write $C_{i,n}^{(m)}$
for the trial of type $i$'s $m$th copy, $D_{j,n}^{(m)}$ for the $j$th
largest such trial, and $T_{n,m}=D_{1,n}^{(m)}$. Set
\[
 B_{n,m}=\log n+(m-1)\log\log n,\qquad \lambda_m=a_\nu/(m-1)!.
\]
For upper extremes we use $E=(-\infty,+\infty]$, with
$y\mapsto e^{-y}$ a homeomorphism onto $[0,\infty)$. A compact subset
of $E$ is bounded below. Vague convergence tests against continuous
compactly supported functions on $E$, including functions nonzero at
$+\infty$. All limiting intensities below give $+\infty$ mass zero.

\begin{theorem}[Joint extremes across copy levels]\label{thm:levels}
Under the model above, for either sampling convention,
\[
 \left(\Xi_{n,m}\right)_{m=1}^M
 =\left(\sum_{i=1}^n\delta_{\mu C_{i,n}^{(m)}/n-B_{n,m}}\right)_{m=1}^M
 \ \Longrightarrow\ (\Xi_m)_{m=1}^M
\]
in the product of the vague topologies on locally finite point measures
on $E$. The $\Xi_m$ are independent Poisson point processes with respective
intensities $\lambda_m e^{-y}\dd y$. Let $S_{m,j}$ be the $j$th arrival of
a rate-one Poisson process for each $m$, using independent processes at
different $m$. For any fixed ranks $r_1,\ldots,r_M\ge1$,
\[
 \left(\mu D_{j,n}^{(m)}/n-B_{n,m}\right)_{m\le M,\ j\le r_m}
 \ \Longrightarrow\ \left(\log\lambda_m-\log S_{m,j}\right)_{m\le M,\ j\le r_m}.
\]
In particular the centered $T_{n,m}$ have independent limits with
distribution functions $\exp(-\lambda_m e^{-y})$.
\end{theorem}

\begin{corollary}[Mixed moments across levels]\label{cor:levelmoments}
For the centered and scaled ranks in Theorem~\ref{thm:levels}, all mixed
polynomial moments and all positive absolute norm moments converge.
One may adjoin finitely many counts $\Xi_{n,m}(A)$ for relatively compact
Borel sets $A\subset E$ with intensity-zero boundaries. The same moment
conclusions hold for this enlarged vector with limiting counts $\Xi_m(A)$.
In particular,
\[
 \lim_{n\to\infty}\frac{\mu^2}{n^2}
 \Cov(D_{j,n}^{(m)},D_{k,n}^{(\ell)})=
 \begin{cases}
 \psi_1(\max\{j,k\}), & m=\ell,\\
 0, & m\ne\ell .
 \end{cases}
\]
\end{corollary}

\begin{corollary}[Fixed batch size: the Xu--Tang model]\label{cor:xt}
For $J\equiv g\ge1$, $\mu=g$ and
\begin{equation}\label{eq:ag}
 a_g=\exp\{-\gamma-\psi(1/g)-\log g\}.
\end{equation}
Thus Theorem~\ref{thm:main} applies with $\lambda=a_g/(m-1)!$.
For example, $a_1=1$, $a_2=2$, and
$a_3=\sqrt3\exp(\pi/(2\sqrt3))$.
\end{corollary}

Xu and Tang~\cite{XuTang} studied the distinct-batch model and obtained
$\Ebb D_{1,n}=(n/g)(\log n+(m-1)\log\log n)+O(mn)$.
For $g=1$, the limiting law reduces to the classical multiple coupon
collector law of Erd\H{o}s and R\'enyi~\cite{ErdosRenyi}.
Ilienko proved the fixed-copy point-process limit~\cite{Ilienko} and then
the ordinary collector's joint completion and point-process limits
\cite[Theorems 3 and 6]{IlienkoExtended}. His collector $r$ is our level
$m=r+1$. For $J\equiv1$, $\mu=a_\nu=1$, so his centering (with the
optional vanishing shifts set to zero) and intensity $e^{-y}\dd y/r!$
agree with ours. He gives the laws on all levels in the product topology.
Doumas and Spektor~\cite[Theorems 14, 20, 23]{DoumasSpektor} treat the
one-copy greedy case $m=1$, including refined mean asymptotics, the variance,
and a Gumbel limit. Their constant $C_g$ equals $(\log a_g)/g$, so their
centering agrees exactly with ours when $m=1$.
Theorem~\ref{thm:levels} extends the joint law to interacting greedy
keep-one batches, with the common amplitude $a_\nu$.
Guetz's use of second arrival times to obtain a conditional matching
with rank deadlines in a Luce permutation~\cite{Guetz} motivated keeping
the intermediate arrivals here. The coupon argument uses independent
Poisson increments and the greedy transition rates. Group-drawing Poisson limits such as
those of Schilling and Henze~\cite{SchillingHenze} count all sampled types;
their retention rule differs from the greedy keep-one rule studied here.
Fluid methods for coupon-type hitting problems also appear in
Gast~\cite{Gast}; here the greedy dynamics are interacting, and a comparison
of their clocks supplies the final passage from fixed-time fluid behavior
to extinction. We use standard facts about Laplace functionals of point
processes, gamma integrals, and martingale inequalities.

\section{The histogram chain and a fixed-time fluid limit}
Poissonize trials at rate $n/\mu$ and use $h$ for this continuous time.
Project each load along the original trajectory to its minimum with $m$.
This projection records every crossing up to $m$, even when the tie rule
consults past uncapped loads. Let $L_j(h)$ count types with load at most $j$,
$0\le j\le c$, and set $L_{-1}=0$.
Define
\begin{equation}\label{eq:Fn}
 F_n(k)=\frac n\mu\begin{cases}
  1-\displaystyle\sum_{\ell=0}^d\nu_\ell
       \dfrac{\binom{n-k}{\ell}}{\binom n\ell},&\text{without replacement},\\[6pt]
  1-\displaystyle\sum_{\ell=0}^d\nu_\ell(1-k/n)^\ell,&\text{with replacement}.
 \end{cases}
\end{equation}
Use $\binom a0=1$, including $a=0$.
A transition that increments a type of load $j<m$ has total rate
\begin{equation}\label{eq:classrate}
 F_n(L_j)-F_n(L_{j-1}).
\end{equation}
Indeed, a batch must avoid all types of load below $j$ and hit at least one
of load $j$. Conditional on the full past, the probability of each such
class at the next trial depends only on the counts, and that transition
decreases $L_j$ alone by one. A batch missing all unfinished types,
including an empty batch, leaves every count fixed. Iterating this kernel
gives the same law of the entire histogram trajectory for every allowed
tie rule. Its jumps in coordinate $j$ record all unlabelled $(j+1)$st
arrival times jointly over $j$. Labelled histories can depend on the rule.
We may henceforth break ties uniformly among distinct types of minimum load.
Every type in a nonempty class of size $N_j=L_j-L_{j-1}$ then has transition rate
\begin{equation}\label{eq:q}
 q_j=\frac{F_n(L_j)-F_n(L_{j-1})}{L_j-L_{j-1}}.
\end{equation}

\begin{lemma}[Rate estimates]\label{lem:rates}
There is a constant $C$ depending only on $d$ such that, if $K=L_c$,
\begin{equation}\label{eq:rates}
 0\le q_j\le1,\qquad q_j\ge1-CK/n
 \quad\text{when }K\le n/2\text{ and }n\ge2d.
\end{equation}
Moreover $F_n(k)\ge\alpha k$, where $\alpha=p_+/\mu>0$, and uniformly in
$0\le k\le n$,
\begin{equation}\label{eq:fluidapprox}
 F_n(k)/n=f(k/n)+O(1/n).
\end{equation}
\end{lemma}
\begin{proof}
For a deterministic nonzero batch size $\ell$ in the subset model,
\[
 F_n(k+1)-F_n(k)
 =\frac\ell\mu\frac{\binom{n-k-1}{\ell-1}}{\binom{n-1}{\ell-1}}
 =\frac\ell\mu\prod_{a=1}^{\ell-1}\left(1-\frac{k}{n-a}\right)
\]
whenever $k\le n-\ell$; the binomial formula remains valid for all $k<n$.
After averaging with weights $\nu_\ell$, these increments are in $[0,1]$.
For $k<K\le n/2$ and $n\ge2d$, the product is at least
$1-2(\ell-1)K/n$. In the replacement model the mean value theorem gives
an increment $(\ell/\mu)(1-\theta/n)^{\ell-1}$ with
$k<\theta<k+1\le K$, which has the same bounds. Since $q_j$ is an average
of increments, one may take $C=2d$.
A nonempty batch hits a set of $k$ types with probability at least $k/n$,
proving the global lower bound. Finally, the fixed-length product defining
the hypergeometric avoidance probability differs uniformly from
$(1-k/n)^\ell$ by $O(1/n)$. For replacement the approximation is exact.
\end{proof}

Let $v_{-1}=0$ and define the deterministic profile by
\begin{equation}\label{eq:ode}
 v_j'=-\{f(v_j)-f(v_{j-1})\},\qquad v_j(0)=1,
 \qquad 0\le j\le c.
\end{equation}

\begin{lemma}[Fixed-time concentration and eventual sparsity]\label{lem:fluid}
For every fixed $b<\infty$ and $\varepsilon>0$, there are positive constants
$A_{b,\varepsilon},a_{b,\varepsilon}$ such that, for all sufficiently large $n$,
\begin{equation}\label{eq:concentration}
 \Pbb\left(\max_{0\le j\le c}\sup_{0\le h\le b}
       |L_j(h)/n-v_j(h)|>\varepsilon\right)
 \le A_{b,\varepsilon}e^{-a_{b,\varepsilon}n}.
\end{equation}
The solution satisfies $0<v_0(h)\le\cdots\le v_c(h)\le1$, every $v_j$
is nonincreasing and tends to zero, and
\begin{equation}\label{eq:v0}
 e^h v_0(h)\longrightarrow a_\nu.
\end{equation}
\end{lemma}
\begin{proof}
The polynomial vector field in \eqref{eq:ode} is Lipschitz on the compact
ordered simplex $0\le v_0\le\cdots\le v_c\le1$ and points inward on its
boundary. For $1\le j\le c$, at $v_j=v_{j-1}$ the derivative of their difference
is $f(v_{j-1})-f(v_{j-2})\ge0$. Hence the solution exists globally in that
simplex. Since $f$ is strictly increasing on $[0,1]$, each derivative is
nonpositive. The limits of successive coordinates must agree: if
$v_j(\infty)>v_{j-1}(\infty)$, its derivative stays strictly negative.
Starting with $v_{-1}=0$ proves that every limit is zero. Also $f(x)\le x$
and $v_0'=-f(v_0)$, so $v_0(h)\ge e^{-h}>0$.

For concentration, write each normalized count as its drift integral plus
a martingale $M_j$. The jumps of $M_j$ have absolute size $1/n$ and its
predictable quadratic variation up to $b$ is at most $b/(\mu n)$, since the
trial rate is $n/\mu$. The compensated counting-process exponential
supermartingale and $e^z-1-z\le z^2/[2(1-|z|/3)]$ for $|z|<3$ give
\[
 \Pbb\left(\sup_{h\le b}|M_j(h)|>z\right)
 \le2\exp\left\{-\frac{nz^2}{2(b/\mu+z/3)}\right\}.
\]
For completeness, apply the exponential supermartingale with parameter
$\theta n$ up to the first crossing of $z$, bound its compensator by
$n\theta^2b/[2\mu(1-\theta/3)]$, and choose
$\theta=z/(b/\mu+z/3)$; do the same for $-M_j$.
Equation~\eqref{eq:fluidapprox}, a union bound over the $m$ coordinates,
and Gronwall's inequality prove \eqref{eq:concentration}.

Finally, separation of variables in $v_0'=-f(v_0)$ gives
\[
 h=\int_{v_0(h)}^1\frac{\dd x}{f(x)},\qquad
 h+\log v_0(h)=\int_{v_0(h)}^1
       \left(\frac1{f(x)}-\frac1x\right)\dd x.
\]
Taking the limit proves \eqref{eq:v0}.
\end{proof}

\begin{proposition}[All deterministic lower-tail profiles]\label{prop:profiles}
For every $0\le j\le c$, the solution of \eqref{eq:ode} satisfies
\[
 v_j(h)\sim a_\nu\frac{h^j}{j!}e^{-h}\qquad(h\to\infty).
\]
\end{proposition}
\begin{proof}
Fix $\rho\in(1/2,1)$. Since $v_j(h)\to0$ and $f(x)=x+O(x^2)$,
for all sufficiently large $h$,
$v_j'\le-\rho v_j+v_{j-1}$. Induction and variation of constants give
$v_j(h)=O((1+h)^j e^{-\rho h})$ for each of the finitely many layers in
question. Expanding the equation more accurately gives, for $j\ge1$,
\[
 (e^h v_j(h))'=e^h v_{j-1}(h)
       +O\bigl(e^h(v_j(h)^2+v_{j-1}(h)^2)\bigr).
\]
The error is integrable because $2\rho>1$. Starting with
\eqref{eq:v0}, integration and induction therefore give
$e^h v_j(h)\sim a_\nu h^j/j!$.
\end{proof}

\section{A simultaneous comparison with independent gamma clocks}
The following is the main estimate. It controls the time of every remaining
copy, including those before a type reaches the cap.

\begin{lemma}[Clock comparison]\label{lem:clock}
Use the symmetric tie rule fixed above, assume $n\ge2d$, and condition on
the full history $\Fcal_b$ at a deterministic time $b$. Suppose exactly $K$
types are unfinished and $K\le\delta n$, where
$\delta\le\min\{1/2,1/(2C)\}$ and $C$ is from Lemma~\ref{lem:rates}.
If type $i$ needs $r_i\in\{1,\ldots,m\}$ more copies, one can construct
conditionally independent $G_i\sim\operatorname{Gamma}(r_i,1)$ and the
actual residual completion times $R_i$ so that
\begin{equation}\label{eq:clockcoupling}
 G_i\le R_i\le G_i+\Delta\quad\text{for every unfinished }i,
 \qquad 0\le\Delta\le\frac{2C}{n}\sum_{i=1}^K G_i.
\end{equation}
More generally, take $P_{i,k}$ to be the $k$th point of one fresh unit-rate
Poisson process per unfinished type, with independent processes across
types, and $G_i=P_{i,r_i}$. If $R_{i,k}$ is the elapsed time after $b$
until its $k$th further copy, then the same $\Delta$ satisfies
\begin{equation}\label{eq:intermediate}
 0\le R_{i,k}-P_{i,k}\le\Delta\qquad(1\le k\le r_i,\ 1\le i\le K).
\end{equation}
For every fixed $p\ge1$,
\begin{equation}\label{eq:clockmoment}
 \bigl(\Ebb[\Delta^p\mid\Fcal_b]\bigr)^{1/p}
 \le C_{m,d,p}K/n.
\end{equation}
More explicitly, if $K>0$ and $s=\sum_i r_i$, then
\begin{equation}\label{eq:clockexplicit}
 \Ebb[\Delta^p\mid\Fcal_b]
 \le\left(\frac{2C}{n}\right)^p\frac{\Gamma(s+p)}{\Gamma(s)}.
\end{equation}
For $K=0$, set $\Delta=0$.
\end{lemma}
\begin{proof}
We first construct the coupling for \emph{every} starting state, without a
sparsity assumption. On an extension of the conditional probability space,
take independent rate-one exponential variables $E_{i,k}$, also independent
of $\Fcal_b$, and put $P_{i,k}=\sum_{\ell=1}^k E_{i,\ell}$. These are the
arrival thresholds of independent unit-rate Poisson processes.
Start each internal time at zero. If type $i$ has made $a_i<r_i$ transitions
since $b$, run its internal time at its current rate $q_i$ from \eqref{eq:q}.
In a fixed state the next external waiting time is
\[
 \min_{i:a_i<r_i,\ q_i>0}
       \frac{P_{i,a_i+1}-A_i}{q_i},
\]
where $A_i$ is its current accumulated internal time. Advance every active
internal time by its rate times this waiting time, then increment the unique
winning type. Completed types have rate zero and leave the construction.
The filtration reveals the starting history and the observed jumps, not
the entire future threshold array.

The exponential memoryless property verifies the chain law inductively:
conditional on the revealed jump history, unused internal residuals are
independent rate-one exponentials. At each step, the winner has rate $q_i$,
and the total jump rate is
$\sum_{i\text{ unfinished}}q_i=F_n(K)>0$ when $K>0$.
Ties have probability zero. There are exactly $\sum_i r_i$ remaining
transitions, so completion occurs in finite time almost surely; no explosion
or positive individual lower-rate assumption is needed for this construction.
It has the same conditional law as the capped collection chain, since its
coordinate transition rates agree. Null trials need not be represented in
this state-changing chain.

Now set $G_i=P_{i,r_i}$. Conditional on $\Fcal_b$, their shapes are fixed
and the $G_i$ are independent $\operatorname{Gamma}(r_i,1)$ variables.
Writing $q_i(h)$ for the predictable rate while type $i$ is unfinished,
continuity of its accumulated internal time gives the exact identity
\[
 \int_b^{b+R_{i,k}}q_i(h)\dd h=P_{i,k},\qquad
 R_{i,k}-P_{i,k}=\int_b^{b+R_{i,k}}(1-q_i(h))\dd h.
\]
Only now use sparsity. Let $K(h)=L_c(h)$. It is nonincreasing, and
\eqref{eq:rates} gives
$1/2\le q_i(h)\le1$ while a type is unfinished. Consequently
$G_i\le R_i\le2G_i$. Define
\[
 \Delta=\frac Cn\int_b^\infty K(h)\dd h.
\]
The rate estimate gives $0\le1-q_i(h)\le CK(h)/n$ throughout each
of these integrals. Hence \eqref{eq:intermediate} holds simultaneously,
including $R_i=R_{i,r_i}$. Moreover, by summing the unfinished indicators,
\[
 \int_b^\infty K(h)\dd h=\sum_{i=1}^K R_i
 \le2\sum_{i=1}^K G_i.
\]
This proves \eqref{eq:clockcoupling}. Conditional on $\Fcal_b$, the sum of
the $G_i$ has law $\operatorname{Gamma}(s,1)$, proving
\eqref{eq:clockexplicit}. Alternatively, Minkowski's inequality gives
$\norm{\sum_i G_i}_{p\mid\Fcal_b}
 \le K\norm{\operatorname{Gamma}(m,1)}_p$, proving \eqref{eq:clockmoment}
with a constant independent of $b$, $n$, and the starting state.
The actual $R_i$ need not be independent, nor are the $G_i$ independent
after conditioning on future events of the coupled chain.
\end{proof}

\begin{remark}
Keeping only the constant lower rate $1-C\delta$ would introduce an error
of order $\delta\log n$ at the maximum. The integrated unfinished population
in \eqref{eq:clockcoupling} instead gives an $L^p$ error of order $\delta$,
uniformly in $n$. This is what allows a fixed fluid time followed by the
limits $n\to\infty$ and then $b\to\infty$.
\end{remark}

\begin{lemma}[Coarse global moments]\label{lem:coarse}
Let $T_n$ be the full completion time in Poissonized time and $D_{1,n}$ the
number of trials. For every fixed $p\ge1$,
\begin{equation}\label{eq:coarse}
 \Ebb T_n^p=O((\log n)^p),\qquad
 \Ebb D_{1,n}^p=O((n\log n)^p).
\end{equation}
The same bounds hold uniformly over initial states with nonnegative loads.
\end{lemma}
\begin{proof}
Divide collection into at most $m$ phases, the $j$th ending when every type
has at least $j$ copies. During a phase, if $k$ types remain at the current
minimum load, this number decreases at continuous rate $F_n(k)\ge\alpha k$.
Its phase duration is therefore dominated by
$\sum_{k=1}^n\operatorname{Exp}(\alpha k)$ with independent summands.
This sum has the distribution of the maximum of $n$ independent
$\operatorname{Exp}(\alpha)$ variables, whose tail above
$\alpha^{-1}(\log n+x)$ is at most $e^{-x}$. Conditional domination in each
phase and the $L^p$ triangle inequality prove the first assertion.

In discrete time the success probability is at least $p_+k/n$.
A phase is dominated by a classical coupon collector that is activated with
probability $p_+$ at each trial. After $t$ trials its probability of being
unfinished is at most $n(1-p_+/n)^t\le ne^{-p_+t/n}$.
Integrating this tail and summing the $m$ phases proves the second bound.
Larger starting loads only remove phases or reduce the numbers still at
the current minimum; the bounds remain valid.
\end{proof}

\section{Independent gamma extremes, including moments}
We record the elementary extreme-value calculation with the moment
estimates needed later. It does not assume independence of the initial
histogram.

\begin{lemma}[Mixed gamma arrays]\label{lem:gamma}
Fix $b\ge0$. Given a random initial configuration, let $G_i$ be independent
conditional on it, with integer shapes $r_i\in\{0,1,\ldots,m\}$ and rate one;
shape zero means $G_i=0$. Suppose the number $N_m$ of shape-$m$ variables
satisfies $N_m/n\to v>0$ in probability. Then
\[
 \sum_{i=1}^n\delta_{b+G_i-B_n}
 \Longrightarrow \operatorname{PPP}(\lambda_b e^{-y}\dd y),
 \qquad \lambda_b=e^b v/c!,
\]
and the largest fixed $r$ values converge jointly to
$(\log\lambda_b-\log S_j)_{j=1}^r$.
If, except on an event of probability $O(e^{-a n})$ for some $a>0$,
$N_m\ge\kappa n$ with $\kappa>0$, then these joint limits also hold with
all fixed absolute and mixed polynomial moments.
\end{lemma}
\begin{proof}
For integer $r\ge1$ and $t\ge0$,
\begin{equation}\label{eq:gammatail}
 Q_r(t):=\Pbb(\operatorname{Gamma}(r,1)>t)
       =e^{-t}\sum_{k=0}^{r-1}\frac{t^k}{k!}.
\end{equation}
Thus, for fixed $y$,
\[
 n Q_m(B_n-b+y)\longrightarrow e^{b-y}/c!,\qquad
 n Q_r(B_n-b+y)\longrightarrow0\quad(r<m).
\]
The density gives the analogous uniform convergence on compact $y$-intervals.
For any nonnegative continuous compactly supported $\phi$, condition on the
shapes and write the Laplace functional as
\[
 \prod_{i=1}^n(1-z_{i,n}),\qquad
 z_{i,n}=\Ebb[1-e^{-\phi(b+G_i-B_n)}\mid(r_i)].
\]
Here $\max_i z_{i,n}=O(1/n)$ and
\[
 \sum_i z_{i,n}\ \longrightarrow\
 \lambda_b\int_{\Rbb}(1-e^{-\phi(y)})e^{-y}\dd y
\]
in probability. Expanding $\log(1-z)$, then using boundedness of the
conditional Laplace functional, proves the point-process assertion.
The same product calculation for finitely many disjoint intervals, including
$(y,\infty)$, gives independent Poisson counts. Their means identify the joint
upper order statistics: under $z=\lambda_b e^{-y}$ the limit becomes a
unit-rate Poisson process on $(0,\infty)$, with successive points $S_j$.

Here are explicit tail bounds for moments. Set $t_n=B_n-b$ and let $Z_{j,n}$
be the $j$th largest of $b+G_i-B_n$. For large $n$ and $x\ge0$, a union bound
and \eqref{eq:gammatail} give, uniformly over \emph{every} shape configuration,
\begin{equation}\label{eq:right}
 \Pbb(Z_{1,n}>x\mid(r_i))\le C_b(1+x)^c e^{-x}.
\end{equation}
Indeed, $n e^{-t_n}=e^b/(\log n)^c$, and
$(t_n+x)^c\le C_b(\log n)^c(1+x)^c$.
On a shape configuration with $N_m\ge\kappa n$, the number of shape-$m$
variables exceeding $t_n-x$ is binomial with mean at least
$A_b e^x$ for $0\le x\le t_n/2$; this follows from the highest term in
\eqref{eq:gammatail} and $t_n\sim\log n$.
For $X\sim\operatorname{Bin}(N,q)$,
\[
 \Pbb(X<j)\le e^{j-1}\Ebb e^{-X}
       \le \exp\{j-1-(1-e^{-1})Nq\}.
\]
Consequently, uniformly over these shape configurations,
\begin{equation}\label{eq:left}
 \Pbb(Z_{j,n}<-x\mid(r_i))\le
 \begin{cases}
 \exp\{j-1-A'_b e^x\},&0\le x\le t_n/2,\\
 \exp\{j-1-A'_b e^{t_n/2}\},&t_n/2<x\le t_n,\\
 0,&x>t_n.
 \end{cases}
\end{equation}
For the middle interval, use monotonicity and the estimate at $t_n/2$.
The contribution of that interval to every fixed tail integral vanishes;
indeed $t_n^p\exp(-A'_b e^{t_n/2})\to0$.
The first and right tails give uniform integrability of every fixed power.
On the exceptional shape event, negative parts are at most $t_n=O(\log n)$;
positive parts have uniformly bounded conditional moments by
\eqref{eq:right}. For every fixed $p>0$, that event's contribution to
$\Ebb|Z_{j,n}|^p$ is at most
$\{t_n^p+C_{b,p}\}O(e^{-an})$, which tends to zero. Applying these estimates
with an exponent strictly larger than $p$ gives uniform integrability of
$|Z_{j,n}|^p$, not just boundedness of its expectation.
Weak convergence and these bounds give the stated moments, using a higher
moment and H\"older's inequality for mixed polynomials.
\end{proof}

\section{Passage to the interacting process}
Let $T_{i,n}$ be type $i$'s Poissonized completion time, and let
$T_{1,n}^{\downarrow}>\cdots>T_{n,n}^{\downarrow}$ be their decreasing order.
Fix a sufficiently large but finite $b$, and put
\[
 \delta_b=2v_c(b),\qquad
 A_{n,b}=\{L_c(b)\le\delta_b n,\ L_0(b)\ge v_0(b)n/2\}.
\]
Choose $b$ so that $\delta_b\le\min\{1/2,1/(2C)\}$.
Lemma~\ref{lem:fluid} implies
\begin{equation}\label{eq:good}
 \Pbb(A_{n,b}^c)\le A_b e^{-a_b n},\qquad
 L_0(b)/n\longrightarrow v_0(b)>0.
\end{equation}
Given $\Fcal_b$, use the construction in the proof of
Lemma~\ref{lem:clock} for all unfinished types. That construction is valid
on $A_{n,b}^c$ as well; only its small-error estimate requires $A_{n,b}$.
Give a completed type the ideal time $b$, and an
unfinished type the ideal time $\widehat T_{i,n}=b+G_i$.
Let $\widehat T_{j,n}^{\downarrow}$ denote their decreasing order.

The number of shape-$m$ variables is exactly $L_0(b)$. By
Lemma~\ref{lem:gamma}, the ideal point process and its largest $r$ points
have the stated limits with
\begin{equation}\label{eq:lambdab}
 \lambda_b=\frac{e^b v_0(b)}{c!}\longrightarrow\lambda,
\end{equation}
including all moments. On $A_{n,b}$ and for all sufficiently large $n$ there
are at least $r$ unfinished types. All their actual and ideal times exceed
$b$, while all completed types have actual times at most $b$.
The coordinatewise comparison \eqref{eq:clockcoupling} therefore gives
\begin{equation}\label{eq:sorterror}
 \max_{1\le j\le r}|T_{j,n}^{\downarrow}
                 -\widehat T_{j,n}^{\downarrow}|\le\Delta
       \quad\text{on }A_{n,b}.
\end{equation}
Write $E_{n,b}=\max_{j\le r}|T_{j,n}^{\downarrow}
-\widehat T_{j,n}^{\downarrow}|$. On the complement of $A_{n,b}$,
$E_{n,b}\le T_n+b+\max_iG_i$. Conditional on any starting state, each
$G_i$ is stochastically bounded by $\operatorname{Gamma}(m,1)$; a union
bound for their maximum gives an unconditional $2p$th moment
$O_b((\log n)^{2p})$. Lemma~\ref{lem:coarse} gives the same bound for $T_n$.
Cauchy--Schwarz, which requires no independence from the bad event, gives
\begin{equation}\label{eq:badmoment}
 \Ebb[E_{n,b}^p\one_{A_{n,b}^c}]
 \le \bigl(\Ebb(T_n+b+\max_iG_i)^{2p}\bigr)^{1/2}
       \Pbb(A_{n,b}^c)^{1/2}
 =O_b((\log n)^p e^{-a_b n/2})=o(1).
\end{equation}
Combining this fact with \eqref{eq:clockmoment} proves
\begin{equation}\label{eq:Lpapprox}
 \limsup_{n\to\infty}
 \norm{\max_{1\le j\le r}|T_{j,n}^{\downarrow}
                 -\widehat T_{j,n}^{\downarrow}|}_p
 \le C_{m,d,p}\delta_b\longrightarrow0\qquad(b\to\infty).
\end{equation}

Define the \emph{centered} vectors
\[
 X_n=(T_{j,n}^{\downarrow}-B_n)_{j=1}^r,\quad
 Y_{n,b}=(\widehat T_{j,n}^{\downarrow}-B_n)_{j=1}^r,\quad
 Z_b=(\log\lambda_b-\log S_j)_{j=1}^r.
\]
For a bounded Lipschitz function of these vectors, its actual and ideal
expectations differ in the limit superior by at most a constant times
$\delta_b$, using the $p=1$ bound in \eqref{eq:Lpapprox}. For each fixed $b$,
$Y_{n,b}\Rightarrow Z_b$; also $Z_b\Rightarrow
Z=(\log\lambda-\log S_j)_{j=1}^r$ as $b\to\infty$.
Taking $n\to\infty$ first and then $b\to\infty$ proves $X_n\Rightarrow Z$.

For moments there is a simpler argument that uses just \emph{one fixed}
admissible entrance time $b_0$. For every finite $q\ge1$, the $L^q$
triangle inequality, \eqref{eq:Lpapprox}, and the ideal moment convergence
give
\begin{equation}\label{eq:centeredmoments}
 \limsup_{n\to\infty}
       (\Ebb\norm{X_n}_\infty^q)^{1/q}
 \le (\Ebb\norm{Z_{b_0}}_\infty^q)^{1/q}
       +C_{m,d,q}\delta_{b_0}<\infty.
\end{equation}
No bound uniform in a growing $b$ is needed here. For any requested power
$p>0$, choose $q>\max\{p,1\}$. The inequality
\[
 \Ebb\bigl[\norm{X_n}_\infty^p
         \one_{\{\norm{X_n}_\infty>R\}}\bigr]
 \le R^{p-q}\Ebb\norm{X_n}_\infty^q
\]
proves uniform integrability, after discarding finitely many $n$.
Truncation and weak convergence now give all absolute norm moments.
For a polynomial of total degree $k$, use $q>\max\{k,1\}$ and the bound
$|P(x)|\le C_P(1+\norm{x}_\infty^k)$ to obtain its expectation limit.
This proves all mixed polynomial moments without inferring integrability
from convergence in probability.

For the point process, take a nonnegative continuous function $\phi$
supported in a compact interval $I$. Let $I^{+1}$ be its enlargement by one,
$M_I=\int_{I^{+1}}e^{-y}\dd y$, and $\omega_\phi(\varepsilon)$ the modulus
of continuity on $\Rbb$, extending $\phi$ by zero. Write $\Xi_n^P$ for the
actual centered Poissonized point measure and $\widehat\Xi_{n,b}$ for its
ideal counterpart. The gamma density calculation, and boundedness of
$L_0(b)/n$, give the first-moment limit
\begin{equation}\label{eq:compactcount}
 \Ebb\widehat\Xi_{n,b}(I^{+1})\longrightarrow\lambda_b M_I
 \qquad\text{for each fixed }b.
\end{equation}
This is a direct calculation, not an inference of moments from weak
point-process convergence. On $A_{n,b}\cap\{\Delta\le\varepsilon\}$,
$0<\varepsilon\le1$, each pair of contributing points is within
$\varepsilon$ and its ideal point lies in $I^{+1}$. Points completed before
$b$ lie outside this interval for large $n$. Thus the difference of the
two integrals of $\phi$ is at most
$\omega_\phi(\varepsilon)\widehat\Xi_{n,b}(I^{+1})$.
Since $|e^{-u}-e^{-v}|\le\min\{1,|u-v|\}$ for $u,v\ge0$,
\eqref{eq:good}, Markov's inequality and \eqref{eq:clockmoment} yield
\begin{equation}\label{eq:laplaceerror}
 \limsup_n\left|\Ebb e^{-\langle\phi,\Xi_n^P\rangle}
        -\Ebb e^{-\langle\phi,\widehat\Xi_{n,b}\rangle}\right|
 \le C_{m,d,1}\delta_b/\varepsilon
       +\lambda_b M_I\omega_\phi(\varepsilon).
\end{equation}
The sequence $\lambda_b$ is bounded and tends to $\lambda$. For fixed
$\varepsilon$, send $b\to\infty$ in this bound and the ideal Laplace limit,
then send $\varepsilon\downarrow0$. This proves \eqref{eq:ppp} in
Poissonized time. The ideal Laplace functional was conditioned only on
$\Fcal_b$, never on the future event $\{\Delta\le\varepsilon\}$.

\section{De-Poissonization and evaluation of the limits}
Take the actual discrete trial sequence independently of rate-one
exponential interarrival variables $U_1,U_2,\ldots$. Poissonization means
\[
 T_{i,n}=\frac\mu n\sum_{k=1}^{C_{i,n}}U_k.
\]
Conditional on $D_{1,n}=N$, the centered partial sums of the $U_k$ are a
martingale. For any integer $q\ge1$, the elementary moment expansion of
independent centered summands, followed by Doob's $L^{2q}$ inequality, gives
\[
 \Ebb\max_{k\le N}\left|\sum_{\ell=1}^k(U_\ell-1)\right|^{2q}
 \le C_q N^q\quad(N\ge1).
\]
In the expansion, any nonzero term has no singleton index, so at most $q$
distinct indices occur; their moments are finite. This proves the terminal
moment bound used by Doob. Independence of the trial sequence and the clocks,
and \eqref{eq:coarse}, now imply
\begin{equation}\label{eq:depois}
 \Ebb\max_{k\le D_{1,n}}
 \left|\frac\mu n\sum_{\ell=1}^k(U_\ell-1)\right|^{2q}
 =O\bigl((\log n/n)^q\bigr)\longrightarrow0.
\end{equation}
Every completion time through the last one is changed by at most this
maximum. Thus the joint laws and moments pass to discrete time. Compactly
supported point-process tests pass by the same tight-count and
uniform-continuity argument used above.

The gamma integral gives
$\Ebb\log S_j=\psi(j)$ and $\Var(\log S_j)=\psi_1(j)$.
For $j<k$, the beta--gamma change of variables shows that $S_j/S_k$ is
independent of $S_k$. Hence
$\Cov(\log S_j,\log S_k)=\Var(\log S_k)=\psi_1(k)$,
which proves \eqref{eq:mean}--\eqref{eq:cov}.
For the spacings, the joint density of
$0<s_1<\cdots<s_r$ is $e^{-s_r}$. Changing variables to
$u_j=s_j/s_{j+1}$, $1\le j<r$, and $s_r$ gives the product density of
independent $u_j\sim\operatorname{Beta}(j,1)$ and
$s_r\sim\operatorname{Gamma}(r,1)$. Therefore $-\log u_j$ are independent
exponentials of rates $j$. This completes the proof of
Theorem~\ref{thm:main}.

To verify Corollary~\ref{cor:xt}, for $J\equiv g$ substitute $t=1-x$ in
\eqref{eq:constants}:
\[
 \log a_g=\int_0^1\left(\frac g{1-t^g}-\frac1{1-t}\right)\dd t.
\]
With an upper cutoff $1-\varepsilon$, set $z=t^g$ in the first integral and
separate $z^{1/g-1}-1$. The singular pieces give
$-\log(1-(1-\varepsilon)^g)+\log\varepsilon\to-\log g$.
The remaining integral is $-\psi(1/g)-\gamma$ by the digamma integral
\cite[\S5.9.16]{DLMF}. The displayed special values follow from the same
integral, or the standard digamma values in \cite[\S5.4]{DLMF}.

\section{Extremes at several copy levels}\label{sec:levels}
Fix $M$ and apply the histogram construction and clock comparison with cap
$M$. When both copies are outstanding, the $m$th copy of a type and its
$\ell$th copy use two thresholds of the same internal process. We first compute the cost of a double
exceedance before transferring the entire point measure.

\begin{lemma}[Two levels of one clock]\label{lem:overlap}
Let $P_k$ be the $k$th point of a rate-one Poisson process. Fix an entrance
time $b$ and a load $0\le s<m<\ell\le M$. Put $L=\log n$,
$t=B_{n,m}+x-b$, $u=B_{n,\ell}+y-b$ and $h=u-t$. For $0\le t\le u$,
\begin{equation}\label{eq:overlap}
 \Pbb(P_{m-s}>t,\ P_{\ell-s}>u)
 =e^{-u}\sum_{a=0}^{m-s-1}\frac{t^a}{a!}
             \sum_{k=0}^{\ell-s-1-a}\frac{h^k}{k!}.
\end{equation}
Uniformly for $x,y$ in fixed compact sets, $n$ times this probability is
$O_{b,M}(L^{-s}(\log L/L)^{\ell-m})$, with the constant also depending
on those sets.
\end{lemma}
\begin{proof}
Condition on $a$ points by time $t$. The independent increment from $t$
to $u$ can have at most $\ell-s-1-a$ points. This gives
\eqref{eq:overlap}. For the asserted range, eventually
$t\sim L$, $h=(\ell-m)\log L+y-x\sim(\ell-m)\log L$ and
$ne^{-u}=e^{b-y}L^{-(\ell-1)}$. The $a$th summand after multiplication
by $n$ is $O(L^{-s}(\log L/L)^{\ell-s-1-a})$.
The smallest exponent is $\ell-m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:levels}]
\emph{The conditional independent-clock array.}
Use symmetric ties and condition on the observed history $\Fcal_b$ up to
deterministic fluid time $b$, including offers and choices up to that time.
For type $i$ with capped load $s_i$ define its ideal calendar time at level
$m$ by $b+P_{i,m-s_i}$ if $s_i<m$, and by $b$ otherwise. Subtract
$B_{n,m}$ and denote the resulting point measure by $\widehat\Xi_{n,b,m}$.
On every entrance configuration the construction of Lemma~\ref{lem:clock}
uses fresh independent processes across types. Already attained levels
have both ideal and actual centered times at most $b-B_{n,m}\to-\infty$.

For $s<m$, formula \eqref{eq:gammatail} gives, at each fixed $x$,
\begin{equation}\label{eq:shapetail}
 nQ_{m-s}(B_{n,m}+x-b)
 =\frac{e^{b-x}}{(m-s-1)!}\,L^{-s}(1+o(1)).
\end{equation}
The estimate is uniform on compact $x$-intervals. For $s=0$ the scaled
one-type measures therefore converge vaguely on $E$ to
$e^b e^{-x}\dd x/(m-1)!$. Indeed the tails give convergence on finite
intervals by subtraction, and their limiting mass above $H$ tends to
zero as $H\to\infty$. For $s>0$ the scaled measures vanish on each
upper tail. The deterministic marks from $s\ge m$ also disappear there.

Choose $\phi_m\ge0$ continuous on $E$ with compact support, all supported
in $[a,+\infty]$ for some real $a$. Write $z_{i,m}=1-e^{-\phi_m}$
evaluated at the corresponding ideal centered time. For each type,
\[
 0\le\sum_m z_{i,m}-\left(1-\prod_m(1-z_{i,m})\right)
 \le\sum_{m<\ell}z_{i,m}z_{i,\ell}.
\]
The conditional expectation of the right side is $o(1/n)$ uniformly
over the finitely many loads, by Lemma~\ref{lem:overlap} at the common
lower endpoint (the random arrival times are diffuse). No independence
between levels of one type enters this inequality. Put
$w_i=\Ebb[1-\prod_m(1-z_{i,m})\mid\Fcal_b]$. Equation~\eqref{eq:shapetail}
gives $\max_i w_i=O_b(1/n)$. Since $L_0(b)/n\to v_0(b)$ in probability,
\[
 \sum_i w_i\ \longrightarrow \sum_{m=1}^M\lambda_{b,m}\int_E (1-e^{-\phi_m(x)})e^{-x}\dd x,
 \qquad \lambda_{b,m}=\frac{e^b v_0(b)}{(m-1)!},
\]
in probability. Here and below the density is integrated on the finite
part of $E$. Conditional independence across types gives the Laplace
functional $\prod_i(1-w_i)$. Its logarithm differs from $-\sum_i w_i$
by $O_b(1/n)$. The conditional Laplace functional thus converges in
probability to the product Poisson functional, and boundedness gives
convergence of its expectation. Only the initial zero-load fraction
enters this limit.

\emph{Returning to the greedy clocks.}
Take $b$ large enough for \eqref{eq:good} with $c=M-1$ and
$\delta_b=2v_{M-1}(b)$. On its good event every outstanding arrival has
the same displacement bound \eqref{eq:intermediate}. For $0<\varepsilon\le1$
the chance of a bad entrance or an error greater than $\varepsilon$ on
a good entrance has limit superior at most $C_{M,d,1}\delta_b/\varepsilon$.
Let $\omega(\varepsilon)$ be the largest of the moduli of continuity of
the $\phi_m$ under ordinary translations of their finite arguments.
It tends to zero since the functions vanish far to the left and have a
finite limit at $+\infty$. Outside those error events, a pair contributing
to either test has its ideal point in $[a-1,+\infty]$. The total test
discrepancy is bounded by $\omega(\varepsilon)$ times the ideal count
there, summed over levels. Directly from \eqref{eq:shapetail} and bounded
convergence of the expected zero-load fraction, this count has mean tending
at fixed $b$ to $e^{1-a}\sum_m\lambda_{b,m}$. Thus the limit superior in
$n$ of the difference in absolute value of the actual and ideal Laplace
functionals is at most
\[
 C_{M,d,1}\delta_b/\varepsilon
  +\omega(\varepsilon)e^{1-a}\sum_{m=1}^M\lambda_{b,m}.
\]
This bound uses the unconditional ideal count; conditioning on a small
future clock error could destroy its product law. By Lemma~\ref{lem:fluid},
$\delta_b\to0$ and $\lambda_{b,m}\to\lambda_m$. Send $b\to\infty$ at fixed
$\varepsilon$, then $\varepsilon\downarrow0$. The Poissonized vector has the
asserted Laplace limit, which determines vague convergence on the finite
disjoint union of the level spaces.

\emph{One trial clock and the last ranks.}
Embed one discrete sequence with symmetric ties in an independent
rate-$n/\mu$ trial clock. The resulting histogram has the Poissonized law
just proved. With $N=T_{n,M}$ the last trial needed, write
\[
 H_n=\frac\mu n\max_{k\le N}\left|\sum_{h=1}^k(U_h-1)\right|.
\]
Equation~\eqref{eq:depois} at cap $M$ gives
$\Ebb H_n^{2q}=O((\log n/n)^q)$ for each integer $q\ge1$.
All the actual centered points in all $M$ levels move by at most $H_n$.
The Poissonized counts on $[a-1,+\infty]$ are tight by the point-process
limit and its diffuse intensity. On $H_n\le\varepsilon$ they bound the
test discrepancy after multiplication by $\omega(\varepsilon)$.
Truncating this tight count and then letting $\varepsilon\downarrow0$
transfers the Laplace limit to discrete time. Histogram trajectory
invariance transfers it to every allowed tie rule.

On $E$, taking any fixed number of largest points is continuous at simple
configurations having enough points and none at $+\infty$. To see this,
isolate the required points in disjoint intervals above a finite cutoff
with no atom on the boundaries. Counts there, including the upper tail
above the largest interval, are eventually constant under vague convergence.
The limiting Poisson processes satisfy these conditions almost surely.
Under $z=\lambda_m e^{-x}$ their ordered points become successive arrivals
of independent unit-rate Poisson processes on $(0,\infty)$. This proves
the asserted joint rank and maximum laws.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:levelmoments}]
The point-process theorem gives joint weak convergence of the ranks and
counts, since evaluation on each of the specified continuity sets is
almost surely continuous. For the ranks, Theorem~\ref{thm:main} already
bounds every fixed absolute moment in the discrete normalization at each
level. Summing over the finite set of levels bounds the corresponding
power of the maximum norm.

For the counts we need an additional bound. It suffices to bound moments
of the number above any fixed lower endpoint $a$ at a given level.
Use one fixed admissible $b$. On the good entrance event the sum of
terminal thresholds has conditional law $\operatorname{Gamma}(s,1)$,
where $s\le Mn$. Take $D=4CM$. From \eqref{eq:clockcoupling} and the
gamma moment generating function at $1/2$,
\[
 \Pbb(A_{n,b}\cap\{\Delta>D\})\le e^{-Mn}2^{Mn}.
\]
The empty state has zero error. On $A_{n,b}\cap\{\Delta\le D\}$ the
Poissonized count on $[a,+\infty]$ is at most the ideal count above
$a-D$ (including its endpoint). Given $\Fcal_b$, the latter is a sum
of independent indicators for this level, each with probability at most
$C_{b,a,D,M}/n$ by \eqref{eq:shapetail} for large $n$.
Its conditional exponential moment at one is bounded by
$\exp((e-1)C_{b,a,D,M})$. On the discarded events the count is at most
$n$, and their probability is exponentially small by \eqref{eq:good}
and the preceding estimate. This bounds every fixed count moment in
Poissonized time. For discrete trials, the count is bounded by the
Poissonized count above $a-1$ when $H_n\le1$. For every $p>0$ its
$p$th moment on $H_n>1$ is at most
$n^p\Ebb H_n^{2q}=o(1)$ on choosing an integer $q>p$.

The enlarged finite vector therefore has bounded absolute norm moments
of every fixed order. For a polynomial of degree $k$ or a norm power $p$,
a norm bound of order $q>\max\{1,k,p\}$ gives uniform integrability and
allows truncation in the joint weak limit. Covariance follows by applying
this to degree two and using independence across levels and
\eqref{eq:cov} within a level.
\end{proof}

If the collection is continued indefinitely, these fixed-level laws also
give convergence of the full sequence of point measures in the countable
product topology. In fact each marginal sequence is tight, so for any
$\eta>0$ choose a compact set of measures at level $m$ with failure
probability at most $\eta 2^{-m}$ uniformly in $n$. Their product is
compact, and the finite projections proved above identify every
subsequential limit. This formulation gives no estimate uniform in a
level chosen as a function of $n$.

\section{Further consequences and scope}
\begin{corollary}[A finite sparse-state mean bound]\label{cor:finite}
Start from any deterministic state with $K$ unfinished types, residual quotas
$r_1,\ldots,r_K\in\{1,\ldots,m\}$, and
$K/n\le\min\{1/2,1/(2C)\}$, $n\ge2d$.
Write $D_{\rm rem}$ for its remaining number of trials and
\[
 H(r_1,\ldots,r_K)=\int_0^\infty
   \left[1-\prod_{i=1}^K(1-Q_{r_i}(t))\right]\dd t,
\]
where $Q_r$ is given by \eqref{eq:gammatail}. Then
\[
 0\le\Ebb D_{\rm rem}-\frac n\mu H(r_1,\ldots,r_K)
 \le\frac{2C}{\mu}\sum_{i=1}^K r_i.
\]
For $K=0$ all terms vanish.
\end{corollary}
\begin{proof}
The integral is the mean maximum of the independent residual gamma clocks.
Taking maxima and expectations in \eqref{eq:clockcoupling} bounds the
continuous residual mean between $H$ and
$H+(2C/n)\sum_i r_i$. Independent exponential trial intervals give
$\Ebb T_{\rm rem}=(\mu/n)\Ebb D_{\rm rem}$; finiteness follows from
Lemma~\ref{lem:coarse}. Rescaling proves the claim.
\end{proof}

This bound can close a truncated finite-state computation with a certified
additive error. It does not reduce the state count of the exact histogram
dynamic program of Xu and Tang~\cite{XuTang}. For small parameters, that
recursion remains an exact way to compute the mean and, by a second-moment
recursion, the variance.

\begin{corollary}[The number still unfinished]\label{cor:counts}
At trial $\lfloor(n/\mu)(B_n+y)\rfloor$, the number of types with fewer
than $m$ copies converges in distribution to
$\operatorname{Poisson}(\lambda e^{-y})$.
For fixed $j$,
\[
 \Pbb(\mu D_{j,n}/n-B_n\le y)\longrightarrow
 e^{-\lambda e^{-y}}\sum_{k=0}^{j-1}\frac{(\lambda e^{-y})^k}{k!}.
\]
\end{corollary}
\begin{proof}
The set $(y,+\infty]$ is a relatively compact continuity set in the
space $E$ of Theorem~\ref{thm:levels}. Its count is exactly the number
unfinished at the stated integer trial, since an integer exceeds a real
threshold precisely when it exceeds its floor. Its limiting Poisson mean
is $\lambda e^{-y}$. The event in the displayed formula says this count
is at most $j-1$. Corollary~\ref{cor:levelmoments} also gives its moments
jointly with counts observed at other fixed levels and offsets.
\end{proof}

\begin{corollary}[Additional independent holding]\label{cor:holding}
Activate each trial independently with probability $p_n\in(0,1]$, performing
one trial of the model above only on activation. Allow $p_n$ to tend to zero.
If $D^{(p)}_{j,n}$ and $C^{(p)}_{i,n}$ count total trials, the limit and
moment conclusions of Theorem~\ref{thm:main} hold with
$\mu D_{j,n}/n$ and $\mu C_{i,n}/n$ replaced by
$p_n\mu D^{(p)}_{j,n}/n$ and $p_n\mu C^{(p)}_{i,n}/n$.
In particular the mean and covariance scales are $n/(p_n\mu)$ and its
square, respectively. The unfinished-count limit of
Corollary~\ref{cor:counts} holds at trial
$\lfloor(n/(p_n\mu))(B_n+y)\rfloor$.
The joint point and moment laws of Theorem~\ref{thm:levels} and
Corollary~\ref{cor:levelmoments} hold with the same time rescaling at
every level.
The finite mean bound of Corollary~\ref{cor:finite} holds with both its
comparison mean and its additive error divided by $p_n$.
\end{corollary}
\begin{proof}
Let $V_\ell$ be independent geometric variables with success probability
$p_n$ and support $\{1,2,\ldots\}$, independent of the active trial sequence.
Then $D^{(p)}_{j,n}=\sum_{\ell=1}^{D_{j,n}}V_\ell$ and similarly for each
type. The variables $p_nV_\ell-1$ are centered and their absolute moments
of every fixed order are bounded uniformly in $p_n$: for example
$\Pbb(p_nV_\ell>x)\le e^{1-x}$ for $x\ge0$.
The same moment expansion and maximal inequality as in
\eqref{eq:depois} show that the uniform scaled clock error tends to zero in
every fixed $L^p$. Stopping this one clock at the active trial $T_{n,M}$
covers all lower levels. Its $2q$th error moment is
$O((\log n/n)^q)$ uniformly in $p_n$, by the same estimate.
The test, rank and exceptional count bounds in
Section~\ref{sec:levels} therefore apply also to the held process.
One can use symmetric ties in this embedding and then apply the
histogram kernel argument to total trials.
For the finite mean bound, conditioning on the active-trial count gives
$\Ebb D^{(p)}_{\rm rem}=\Ebb D_{\rm rem}/p_n$ exactly.
For comparison, finite variances are not simply divided by $p_n^2$:
\[
 \Var(D^{(p)}_{j,n})=
 \frac{\Var(D_{j,n})+(1-p_n)\Ebb D_{j,n}}{p_n^2}.
\]
The additional term vanishes on the stated normalized variance scale by
Lemma~\ref{lem:coarse}.
\end{proof}

The proofs require fixed $m$ and fixed bounded positive-mean batch law.
They do not establish growing-$m$ or growing-batch regimes, nonuniform type
weights, a central limit theorem for the moving histogram, or a quantitative
rate for the final Gumbel approximation. A fixed-time concentration theorem
and the integrated clock comparison suffice for the completion results;
no moving-tail normal approximation is asserted or required.

\end{document}